\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,microtype}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
  pdftitle={The Waldschmidt constant of the Klein configuration},pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\hatA}{\widehat\alpha}
\newcommand{\hatR}{\widehat\rho}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\im}{im}
\title{\textcolor{ink}{The Waldschmidt constant of the Klein configuration}\\
       \large An exact characteristic-13 proof of Conjecture 5.8}
\author{Daniel Cahill}
\date{30 December 2026 \quad (version 2)}
\begin{document}
\maketitle
\begin{abstract}
We prove that $28H-2E_4-5E_3$ is nef on the blowup of the complex
projective plane at the $49$ singular points of the Klein arrangement,
as conjectured by Bauer, Di~Rocco, Harbourne, Huizenga, Seceleanu and
Szemberg. It follows that the Waldschmidt constant of the reduced point
ideal is $13/2$ and its asymptotic resurgence is $16/13$. The proof uses
an explicit irreducible degree-$28$ form over $\FF_{169}$ with orders
$2$ at the $21$ quadruple points and $5$ at the $28$ triple points. A
finite-jet argument proves the needed B\'ezout bound, and specialization
of mixed-jet matrices transfers the inequality to every complex form,
without a degree cutoff or a symmetry hypothesis. A uniform saturation
estimate proved by elementary graded Rees-algebra patching yields the
resurgence. An accompanying Lean~4 formalization verifies the numerical
curve criterion for the standard plane-blowup presentation, and the two
exact invariants of the actual point ideal. This revised AI-assisted
preprint gives a different, purely algebraic proof of the statements
made in version~1.
\end{abstract}

\section{Introduction and statement}
The singular locus of the Klein arrangement of $21$ lines consists of
$21$ quadruple points and $28$ triple points. Conjecture~5.8 in
\cite{BauerNegative} predicts a nef class on their blowup; the authors'
Theorem~5.7 gives the lower bound $661/102$ for the Waldschmidt constant,
and their Proposition~3.1 gives the upper bound $13/2$. Remark~7.6 of
that paper connects the conjecture to asymptotic resurgence. The special
characteristic-$7$ arrangement considered in their Section~9 has
additional incidence geometry, and its value $25/4$ is not the characteristic-zero
answer. Seceleanu studied the Klein configuration and its finite-field
models in \cite[Section~4.2]{Seceleanu}, including the three octic generators
and noncontainment of the third symbolic power in the square. These
coordinates and the use of finite fields are established prior work.
The recent treatment by Calvo--Huizenga--Szemberg \cite{Calvo} explains
the continuing interest in the still-undetermined complex Klein
constant.

Let $\mathcal Q,\mathcal T$ denote the quadruple and triple sets,
$\mathcal P=\mathcal Q\sqcup\mathcal T$, and let $I\subset S=\CC[x,y,z]$
be their reduced homogeneous ideal. For $p\in\mathcal P$, write $\mathfrak p_p$
for the homogeneous ideal of the corresponding projective point. We use
\[
 I^{(m)}=\bigcap_{p\in\mathcal P}\mathfrak p_p^m,
 \qquad \alpha(J)=\min\{d:J_d\ne0\}.
\]
Let $X=\operatorname{Bl}_{\mathcal P}\PP^2_{\CC}$, let $H$ be the line-class
pullback, and put $E_4=\sum_{p\in\mathcal Q}E_p$ and
$E_3=\sum_{p\in\mathcal T}E_p$. The numerical invariants in question are
\[
 \begin{aligned}
 \hatA(I)&=\lim_{m\to\infty}\frac{\alpha(I^{(m)})}{m},\\
 \hatR(I)&=\sup\left\{\frac mr:m,r\ge1,\ I^{(mt)}\not\subseteq I^{rt}
   \text{ for all sufficiently large integers }t\right\}.
\end{aligned}
\]
The second quantity is not ordinary resurgence.

\begin{theorem}\label{main}
The divisor $D=28H-2E_4-5E_3$ is nef on $X$. Moreover,
\[
     \boxed{\hatA(I)=\frac{13}{2},\qquad \hatR(I)=\frac{16}{13}.}
\]
The nefness and Waldschmidt assertions are Conjecture~5.8 in
\cite{BauerNegative}; the last assertion is the consequence stated in
its Remark~7.6.
\end{theorem}

The central step is a lower bound for every degree and every mixed
multiplicity tuple, stronger than the equal-multiplicity bound needed
for $\hatA(I)$. We first establish it in characteristic thirteen by a
square-zero certificate. No lifting of that certificate to characteristic
zero is asserted or needed.

\section{Integral configuration and a finite-field certificate}\label{config}
Choose $u\in\CC$ satisfying $u^2+u+2=0$, and put $\mathcal O=\ZZ[u]$.
As in \cite[author preprint Section~4.1]{BauerLines} and
\cite[Section~4.2]{Seceleanu}, use the line normals
\begin{equation}\label{normals}
 e_i\ (1\le i\le3),\quad
 e_i\pm e_j\ (i<j),\quad
 (u,\pm1,\pm1)\text{ with the position of }u\text{ arbitrary}.
\end{equation}
These are $21$ distinct lines. The polynomial $T^2+T+2$ has no root in
$\FF_{13}$ (its discriminant $-7\equiv6$ is not a square), so reduction
modulo $13$ maps $\mathcal O$ onto the field
\[
 k=\FF_{13}[\bar u]/(\bar u^2+\bar u+2)\cong\FF_{169}.
\]
We use $\bar u$ for the residue root. For each point, take the cross product
of any fixed pair of normals spanning its pencil. These are homogeneous
coordinate vectors over $\mathcal O$.

\begin{lemma}\label{incidence}
The configuration has good reduction at $13$: the $49$ points are distinct,
all cross-product representatives are nonzero, and the line-incidence
supports agree in characteristic zero and $13$. Every line contains four
points of each type. Moreover, the linear form $h=x+2y+4z$ is nonzero at
all $49$ points in both fields.
\end{lemma}
\begin{proof}
For each of the $\binom{21}2=210$ unordered pairs, take its cross product
and test the dot products with the $21$ normals. The resulting supports
are exactly $28$ different three-element sets and $21$ different
four-element sets, in both fields; equal supports give proportional
nonzero cross products and different supports give distinct projective
points. The individual incidence counts and evaluations of $h$ give the
remaining assertions. Appendix~\ref{finite-check} gives the exact arithmetic
rules and a reproducible check. The formal certificate checks all pairs
and all incidences on the actual homogeneous coordinates.
\end{proof}

\subsection{The explicit form}
For $(a,b,c)$ with $a\ge b\ge c\ge0$, let $M_{abc}$ denote the sum of
\emph{distinct} permutations of $x^{2a}y^{2b}z^{2c}$. Define the following
form in $k[x,y,z]$, with $\mathcal C$ the coefficient rows in Table~\ref{coefs}:
\begin{equation}\label{fiber}
 F=\sum_{(a,b,c;r,s)\in\mathcal C}(r+s\bar u)M_{abc}.
\end{equation}
All triples sum to $14$; there are $22$ displayed orbits and $111$ expanded
nonzero terms. The normalization is chosen so that the coefficient of
$x^{26}y^2$ is $1$.

\begin{table}[!ht]
\centering
\caption{The exact degree-$28$ form over $k=\FF_{169}$.}
\label{coefs}
\small
\begin{tabular}{@{}r@{\quad}r@{\quad}r@{\qquad}rr@{\qquad\quad}r@{\quad}r@{\quad}r@{\qquad}rr@{}}
\toprule
$a$&$b$&$c$&$r$&$s$&$a$&$b$&$c$&$r$&$s$\\
\midrule
13&1&0&1&0&8&6&0&9&11\\
12&2&0&6&7&8&5&1&12&12\\
12&1&1&5&12&8&4&2&12&6\\
11&3&0&5&6&8&3&3&8&5\\
11&2&1&12&11&7&7&0&1&9\\
10&4&0&7&7&7&6&1&5&11\\
10&3&1&12&7&7&5&2&6&8\\
10&2&2&11&9&6&6&2&1&6\\
9&5&0&4&10&6&5&3&3&11\\
9&4&1&12&3&6&4&4&8&8\\
9&3&2&0&2&5&5&4&1&0\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{fiber-orders}
The form $F$ has order exactly $2$ at every reduced quadruple point
and order exactly $5$ at every reduced triple point.
\end{lemma}
\begin{proof}
At a nonzero homogeneous vector $p$ representing a point, fix a nonzero
coordinate and vary the other two. The coefficient of the jet with
orders $j_1,j_2$ in those two coordinate directions is obtained by the
binomial formula. In particular for the expanded coefficient list
$F=\sum_e f_e x^{e_1}y^{e_2}z^{e_3}$, the coefficient of the translated
monomial of exponent $\beta$ is
\begin{equation}\label{hasse}
 \sum_{e\ge\beta}f_e\prod_{i=1}^{3}\binom{e_i}{\beta_i}p_i^{e_i-\beta_i},
\end{equation}
with $\beta_i=0$ on the fixed coordinate. Since that coordinate is
nonzero, this is a genuine affine chart for the homogeneous point ideal,
up to multiplication by a unit. Formula~\eqref{hasse} works in any
characteristic; division by factorials is unnecessary. For each of the
$49$ points all the coefficients of total order smaller than the stated
order vanish, and at least one of the coefficients at the stated order
is nonzero. Table~\ref{coefs} and Appendix~\ref{finite-check} reproduce these
finite checks; the formal result establishes membership in the actual
point-ideal powers and nonmembership in their next powers.
\end{proof}

\subsection{Irreducibility by a line and its norm}
\begin{lemma}\label{irreduc}
The homogeneous form $F$ is irreducible in $k[x,y,z]$.
\end{lemma}
\begin{proof}
Restrict to the line $[1:t:2t+4]$. The polynomial restriction is
$A(t)+\bar u B(t)$, where $A,B\in\FF_{13}[t]$ have degree $28$ and leading
coefficients $6,1$ respectively. Since the conjugate of $\bar u$ is
$-1-\bar u$, the norm is $A^2-AB+2B^2$. The monic polynomial
\[
 N(t)=11\bigl(A(t)^2-A(t)B(t)+2B(t)^2\bigr)
\]
has degree $56$. Direct arithmetic gives
\begin{equation}\label{gcds}
 \gcd\bigl(N,t^{13^j}-t\bigr)=1 \quad (j=1,\ldots,28).
\end{equation}
The coefficient arrays and the exact modular algorithm appear in
Appendix~\ref{finite-check}. A reducible degree-$56$ polynomial has an
irreducible factor of degree $j\le28$; such a factor divides
$t^{13^j}-t$ by the finite-field identity. Equation~\eqref{gcds} is therefore
an irreducibility certificate for $N$.

If a nonconstant factor of $A+\bar u B$ has degree $r\le28$, select an
irreducible factor and a root of it in an extension of $k$ of degree $r'$,
where $r'\le r$. The same root annihilates $N$, and the extension has
$\FF_{13}$-degree $2r'$. Irreducibility of $N$ implies $56\le2r'$.
Thus no proper nonconstant factor of the line restriction is possible.

To pass back to the plane, apply the invertible homogeneous substitution
$(x,y,z)=(s,t,v+2t+4s)$. The resulting polynomial has degree $28$ in $t$,
and its leading coefficient is the nonzero constant $6+\bar u$.
In any nontrivial factorization the factors are homogeneous, their
$t$-leading coefficients multiply to that constant, and hence both
are nonzero constants. Since each positive total degree then equals
its $t$-degree, specialization at $s=1,v=0$ preserves both positive
factor degrees. It would factor the irreducible line polynomial,
a contradiction. This proves irreducibility over $k$ itself, which is
all that will be needed.
\end{proof}

\begin{remark}
The certificate concerns a particular irreducible polynomial on the
special fiber, not an asserted characteristic-zero polynomial of the
same class. Although absolute irreducibility can also be checked using
a smooth $k$-rational point, it is not required for the argument below.
\end{remark}

\section{An all-degree inequality over the finite field}\label{all-degree}
We give an elementary form of the plane B\'ezout inequality suited to
replay in exact arithmetic. It uses no algebraic closure, intersection
multiplicity library, or infinite-field assumption.

\begin{lemma}[Mixed point orders]\label{bezout}
Let $K$ be a field and let $f,g\in K[x,y,z]$ be nonzero relatively prime
homogeneous forms of degrees $d,e$. Suppose finitely many distinct
$K$-rational projective points $p$ lie in one linear chart. If $a_p,b_p$
are arbitrary nonnegative integer lower bounds on their orders for $f,g$,
then
\[
             \sum_p a_pb_p\le de.
\]
\end{lemma}
\begin{proof}
Discard zero products and identify the common chart with $K^2$.
At a remaining point write the local Taylor polynomials in two variables.
Truncate their products at total degree $a+b-1$, where $a=a_p,b=b_p$:
that is, work in the vector space of monomials of total degree smaller
than $a+b-1$. Its dimension is $T(a+b-1)$, where
$T(n)=n(n+1)/2$. The images of multiples of $f$ and $g$ have total
dimension at most $T(b-1)+T(a-1)$, since the factors have orders at least
$a$ and $b$. The local quotient by these two product spaces therefore
has dimension at least
\[
 T(a+b-1)-T(b-1)-T(a-1)=ab.
\]
Powers of distinct affine maximal ideals are pairwise comaximal.
The Chinese remainder theorem thus gives a surjection from the affine
polynomial ring to the product of these local quotients. The product is
finite-dimensional, so this surjection is already obtained by polynomials
of sufficiently large total degree. Homogenizing with the common chart
form gives a surjection from the space of degree-$n$ ternary forms for
all large $n$. This surjection kills the degree-$n$ part of $(f,g)$.

For $n\ge d+e$, the relation $fu+gv=0$ is necessarily
$(u,v)=(gw,-fw)$ because $f,g$ are relatively prime. Consequently the
quotient of degree-$n$ forms by the degree-$n$ part of $(f,g)$ has dimension
\begin{align*}
 \binom{n+2}{2}-\binom{n-d+2}{2}-\binom{n-e+2}{2}
     +\binom{n-d-e+2}{2}=de.
\end{align*}
It surjects onto a space whose dimension is at least $\sum a_pb_p$,
proving the inequality. The cases of a constant polynomial or no
positive products are immediate.
\end{proof}

Assign weights $w_p=2$ on $\mathcal Q$ and $w_p=5$ on $\mathcal T$,
using the same labels on the reduced points. The key numerical identity is
\begin{equation}\label{squarezero}
       \sum_p w_p^2=21\cdot2^2+28\cdot5^2=784=28^2.
\end{equation}

\begin{lemma}\label{special-bound}
For every nonzero homogeneous form $g\in k[x,y,z]$,
\begin{equation}\label{star}
              \sum_p w_p\ord_p(g)\le28\deg(g).
\end{equation}
\end{lemma}
\begin{proof}
If $F$ does not divide $g$, Lemma~\ref{irreduc} and factoriality show that
$F$ and $g$ are relatively prime. Apply Lemma~\ref{bezout} with the common
chart from Lemma~\ref{incidence}, using the exact orders of $F$ from
Lemma~\ref{fiber-orders}. If $F$ divides $g$, write $g=F^a g_0$, where $a$ is
maximal and $F\nmid g_0$. Multiplicities add under products: in translated
chart coordinates the product of the two first nonzero homogeneous terms
is nonzero in the polynomial ring. Hence
\[
 \sum_p w_p\ord_p(g)=a\sum_p w_p^2+\sum_p w_p\ord_p(g_0)
 \le 784a+28\deg(g_0)=28\deg(g).
\]
A constant $g_0$ causes no exception. This argument bounds arbitrary forms,
not merely invariant divisors or irreducible curves of bounded degree.
\end{proof}

\section{Specialization and the complex nef divisor}\label{transfer}
We now transfer this inequality for \emph{all} multiplicities, taking care
not to reduce arbitrary complex coefficients modulo a prime.

\begin{lemma}[Mixed-jet specialization]\label{specialize}
For every $d\ge0$ and every tuple $(m_p)_{p\in\mathcal P}$ of nonnegative
integers, existence of a nonzero homogeneous complex form of degree $d$
with orders at least $m_p$ implies existence of a nonzero degree-$d$ form
with the same order lower bounds at the reduced points over $k$.
\end{lemma}
\begin{proof}
Use the fixed cross-product representatives in $\mathcal O^3$. At each
point choose a coordinate which stays nonzero after reduction; by
Lemma~\ref{incidence} one exists. This same coordinate is nonzero over
$\CC$. Formula~\eqref{hasse}, keeping that coordinate fixed and requiring
all jet coefficients of total order $<m_p$ to vanish, is a set of linear
conditions on the coefficients of a form of degree $d$. Its entries lie
in $\mathcal O$. Collect all rows into a matrix $J$ with
$\binom{d+2}{2}$ columns. Its kernel is exactly the specified space in
both fields. This is simply the point-ideal-power condition after an
invertible linear change with the chosen pivot.

If reduction $\bar J$ had full column rank, a square minor of full column
size would be nonzero over $k$. Its determinant over $\mathcal O$ is then
nonzero, and stays nonzero under the chosen embedding into $\CC$.
That would force the complex matrix to have trivial kernel, contrary
to the hypothesis. Thus $\bar J$ has nontrivial kernel over $k$, giving
the desired form. In particular no reduction of the coefficients of the
original complex form, and no flat lifting of $F$, is required.
\end{proof}

\begin{corollary}\label{mixed}
For every nonzero homogeneous complex form $g$ of degree $d$,
\begin{equation}\label{mixed-bound}
    2\sum_{p\in\mathcal Q}\ord_p(g)+5\sum_{p\in\mathcal T}\ord_p(g)\le28d.
\end{equation}
\end{corollary}
\begin{proof}
Use its actual orders as the lower bounds in Lemma~\ref{specialize}.
The resulting nonzero form over $k$ has degree $d$ and orders at least
those bounds. All weights are positive, so Lemma~\ref{special-bound}
proves~\eqref{mixed-bound}.
\end{proof}

\subsection{The geometric dictionary}
Every irreducible curve on $X$ is either an exceptional curve $E_p$ or
the strict transform of its irreducible plane image. Indeed the blowup
is an isomorphism outside its centers; every exceptional fiber is a
projective line, and an irreducible curve meeting that open set is the
closure of its restriction there. Every irreducible plane curve has an
irreducible homogeneous equation, since the ternary polynomial ring is
a UFD and such a prime ideal has height one. Its degree $d$ and the point
orders $m_p$ give the strict-transform class $dH-\sum_p m_pE_p$. In local
coordinates the two blowup charts $(a,b)=(s,st)$ and $(st,s)$ exhibit
exactly the exceptional factor $s^{m_p}$; its residual term is nonzero on
the generic exceptional line. These are the standard plane-blowup
intersection rules $H^2=1$, $H E_p=0$, $E_pE_q=-\delta_{pq}$ (see, e.g.,
\cite[Tags~01OF and 080C]{Stacks} for the local blowup construction).

It follows that $D E_p=w_p>0$, whereas the degree of $D$ on a strict
transform is $28d-\sum_p w_pm_p\ge0$ by~\eqref{mixed-bound}. All
irreducible curves are covered, proving that $D$ is nef. Conversely,
nefness implies~\eqref{mixed-bound}, first for irreducible plane forms
and then for products, since their degrees and point orders add. Thus
the all-forms criterion is exactly the standard numerical presentation
of the nefness assertion, not a relaxation of it.

\section{The Waldschmidt constant}\label{wald}
A nonzero homogeneous element of $I^{(m)}$ of degree $d$ satisfies
$28d\ge (2\cdot21+5\cdot28)m=182m$ by Corollary~\ref{mixed}. Hence
$\alpha(I^{(m)})\ge13m/2$ for every $m$.
For the matching upper bound, let $k_0\ge1$ be an integer. The number of
coefficients of a degree-$28k_0+2$ ternary form exceeds the number of linear
conditions imposing orders $2k_0$ at the quadruple points and $5k_0$ at
the triple points by
\[
 \binom{28k_0+4}{2}-21\binom{2k_0+1}{2}-28\binom{5k_0+1}{2}=7k_0+6>0.
\]
Thus a nonzero such form exists without any independence assumption.
Let $L$ be the product of the $21$ arrangement equations; it has orders
$4,3$ on the respective point sets. Multiplying the form by $L^{3k_0}$
gives a nonzero element of $I^{(14k_0)}$ of degree $91k_0+2$. For arbitrary
$m\ge1$, take $k_0=\lfloor m/14\rfloor+1$. Then
\[
       \frac{13m}{2}\le \alpha(I^{(m)})\le91k_0+2\le\frac{13m}{2}+93.
\]
Division by $m$ and the squeeze theorem establish the actual limit
$\hatA(I)=13/2$, without restricting to a subsequence.

\section{Ordinary powers and asymptotic resurgence}\label{rise}
We include a direct proof of the asymptotic containment bound to keep
this part of the argument independent of external regularity theorems.
The required finite calculation is modest: three explicit octics and
ranks of low-degree linear maps. The resulting containment has a single
additive constant, valid for \emph{all} ordinary powers.

\subsection{Initial degree and eventual generation}
\begin{lemma}\label{octic}
We have $\alpha(I)=8$. There are three octics $f_0,f_1,f_2$ whose ideal
$B=(f_0,f_1,f_2)$ is contained in $I$ and satisfies $B_d=I_d$ for all
$d\ge12$.
\end{lemma}
\begin{proof}
Take the octics of Appendix~\ref{octics}. Substitution at the $49$ literal
points proves they belong to $I$. They are nonzero. The homogeneous
point evaluation matrix in degree $7$ has column rank $36$ (the total
number of monomials). Hence no nonzero form of degree at most seven
belongs to $I$, because multiplication of any such lower-degree form
by a monomial gives a nonzero degree-seven form vanishing on all points.

Evaluation at the points in degree $11$ is surjective, and so is evaluation
in all degrees $d\ge11$, by multiplying by the fixed linear form $h$ from
Lemma~\ref{incidence} and dividing the desired values by its evaluations.
In degree $12$ the kernel dimension is therefore $91-49=42$.
The $45$ products of the octics with degree-four monomials span a space
of dimension at least $42$, contained in this kernel. Thus $B_{12}=I_{12}$.
The appendix gives exact checks of these ranks; all are witnessed by
minor rank in characteristic $13$, whose lower bound transfers to the
complex field. The independent formal certificate uses characteristic-zero
row identities for degrees seven and twelve and degree-eleven separator
forms.

For the inductive step, suppose $B_{d-1}=I_{d-1}$, with $d\ge13$, and
let $f\in I_d$. Since evaluation is surjective in degree $d-2$, choose
forms $g_i$ in that degree with
$g_i(p)=(\partial_i f)(p)/h(p)$ at every point. Thus
$\partial_i f-hg_i$ belongs to $I_{d-1}=B_{d-1}$. Euler's formula gives
$h(p)\sum_i x_i(p)g_i(p)=d f(p)=0$, so
$\sum_i x_i g_i\in B_{d-1}$. It follows that
\[
 df=\sum_i x_i(\partial_i f-hg_i)+h\sum_i x_i g_i\in B_d.
\]
As the field has characteristic zero, $f\in B_d$. Induction proves the
statement. In particular we need not assume a minimal presentation of
$I$ merely from its Hilbert function.
\end{proof}

\subsection{A uniform saturation estimate}
\begin{lemma}\label{sat}
There exists an integer $C\ge0$ such that, for every $r\ge0$ and every
$d\ge8r+C$,
\begin{equation}\label{sat-bound}
       (I^{(r)})_d\subseteq(B^r)_d\subseteq(I^r)_d.
\end{equation}
\end{lemma}
\begin{proof}
Let $S=\CC[x_0,x_1,x_2]$ and $R=S[Y_0,Y_1,Y_2]$. Grade $R$ by
$\deg x_i=1,\deg Y_j=0$ and grade $S[z]$ by $\deg z=-8$ (using an
auxiliary variable $z$ independent of the three $x_i$).
Consider the homogeneous algebra map
\[
 \psi:R\longrightarrow S[z],\qquad x_i\mapsto x_i,\quad Y_j\mapsto f_jz.
\]
Its image is the Rees algebra $\bigoplus_{r\ge0}B^rz^r$.
The polynomial ring $R$ is Noetherian; the kernel of $\psi$ has a finite
homogeneous generating set, and the kernel of the map from the shifted
free module on those generators has another such set. In particular,
there is an exact sequence at the middle two terms of
\[
   F_2\xrightarrow{d_2}F_1\xrightarrow{d_1}R\xrightarrow{\psi}S[z],
\]
where $F_1,F_2$ are finite graded free modules. Write $s_j$ for the shifts
in $F_2$, i.e., a component of a homogeneous vector of degree $q$ is a
polynomial of degree $q-s_j$. Choose $C$ nonnegative and at least the
largest shift plus two, with $C=2$ if $F_2=0$.

By Lemma~\ref{octic}, $B$ and $I$ agree after localizing at each $x_i$.
On such a chart the retained point ideals are pairwise comaximal; those
whose points lie outside the chart are unit ideals after localization.
Hence $I^{(r)}$ and $B^r$ agree in each of these localizations. Given a
homogeneous $f\in I^{(r)}$ of degree $d\ge8r+C$, write $q=d-8r$.
The element $fz^r$ has homogeneous degree $q$ and therefore has lifts
$a_i\in (R_{x_i})_q$ under $\psi$.

On the three double overlaps lift the cyclic differences
$a_1-a_0,a_2-a_1,a_0-a_2$ to homogeneous vectors
$c_{01},c_{12},c_{20}$ in the corresponding localizations of $F_1$.
Their sum lies in the kernel of $d_1$ on the triple overlap, so it lifts
to a vector $b$ in the triple localization of $F_2$. In each component of
$b$, the sum of the three $x_i$ exponents is $q-s_j\ge-2$; the $Y$-variables
have weight zero. Consequently at least one of the three exponents is
nonnegative. Split monomials according to such an exponent. This writes
$b=b_{01}+b_{12}+b_{20}$ with each term defined on its indicated double
overlap (where precisely the omitted variable cannot have a negative
exponent). Subtracting $d_2(b_{ij})$ from the respective $c_{ij}$ makes
their cyclic sum zero, without affecting their images under $d_1$.

For clarity, a cyclic family of Laurent polynomials $c_{01}+c_{12}+c_{20}=0$
with these double-chart conditions is a family of differences
$c_{01}=v_1-v_0$, $c_{12}=v_2-v_1$, $c_{20}=v_0-v_2$ with $v_i$ defined
on the single chart $x_i\ne0$. Indeed let $v_0$ be minus the part of $c_{01}$
whose $x_0$ exponent is negative. Its $x_1$ exponent cannot also be
negative, by the zero cyclic sum and the other chart conditions. Its
$x_2$ exponent is already nonnegative. Put $v_1=v_0+c_{01}$ and
$v_2=v_0-c_{20}$; the remaining chart conditions follow from the same
coefficientwise identity. The argument is componentwise and respects
all degree shifts.

After replacing $a_i$ by $a_i-d_1(v_i)$, these local lifts agree. They lie
in the intersection of the three single-coordinate localizations inside
the Laurent polynomial ring, which is $R$. Hence $fz^r$ lies in $\im\psi$.
Comparing the coefficient of $z^r$ yields $f\in B^r$ as required.

The formal proof implements this same patching after clearing a common
denominator $(x_0x_1x_2)^N$, using two finite homogeneous syzygy stages
and divisibility of individual monomials. Thus no uniform regularity
bound is assumed as a mathematical hypothesis; a fixed constant is
proved to exist, independent of $r$ and the denominator exponent.
\end{proof}

\subsection{The exact supremum}
For positive integers $m,r$ with $m/r<16/13$, choose $t$ sufficiently
large. The upper bound from Section~\ref{wald} gives a nonzero element
of $I^{(mt)}$ of degree at most $13mt/2+93<8rt$. Since $\alpha(I)=8$,
no nonzero element of $I^{rt}$ can have that degree. Therefore
$I^{(mt)}\not\subseteq I^{rt}$ for every sufficiently large $t$.
Conversely if $m/r>16/13$, the lower bound gives
$\alpha(I^{(mt)})\ge13mt/2>8rt+C$ for every sufficiently large $t$.
All homogeneous components of $I^{(mt)}$ then satisfy the threshold of
Lemma~\ref{sat}; moreover $m>r$ and $I^{(mt)}\subseteq I^{(rt)}$.
Thus $I^{(mt)}\subseteq I^{rt}$ for every sufficiently large $t$.
Positive rational numbers approach $16/13$ from below, establishing
$\hatR(I)=16/13$. The behavior at the threshold itself is not needed to
compute this supremum. Together with the preceding sections this
completes Theorem~\ref{main}.

\section{Formal verification and scope}\label{formal}
The accompanying Lean~4 project is pinned to Lean~4.19.0 and Mathlib
commit:
\begin{center}\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}\end{center}
It implements
the actual homogeneous forms and powers of the literal projective point
ideals. Its independent finite-field section proof reduces the genuine
ternary equation to the actual line polynomial, and checks all $28$
Frobenius coprimality steps with exact polynomial identities. It proves
the general plane inequality from truncated jets, Chinese remaindering
and the large-degree quotient dimension. Every degree and all independent
nonnegative multiplicities are admitted by the specialization theorem.
The fixed Rees saturation bound and the limiting and supremum statements
are derived from their definitions. The core theorem names are given in
Table~\ref{lean-map}.

\begin{table}[!ht]
\caption{Manuscript-to-Lean correspondence (final theorem names abbreviated
by omitting their common namespace prefixes).}\label{lean-map}
\centering\small
\begin{tabular}{@{}p{0.33\linewidth}p{0.63\linewidth}@{}}
\toprule
Mathematical obligation & Module / theorem \\
\midrule
Literal point configuration & \texttt{Klein49.Incidence}; \texttt{Original} \\
Exact orders of $F$ & \texttt{Fiber13.All}: \texttt{exact\_orders} \\
Irreducibility of $F$ & \texttt{SectionIrreducible}: \texttt{section\_irreducible} \\
Mixed-order B\'ezout & \texttt{Klein49.Bezout.ProjectiveBound}: \texttt{ray\_bezout} \\
Transfer of all forms & \texttt{NefKleinTransfer}: \texttt{klein49\_forms\_specialize} \\
Unrestricted complex bound & \texttt{NefFinal}: \texttt{klein49\_allForms\_nef} \\
All curves; both directions & \raggedright \texttt{NefFinal}: \texttt{klein49\_every\_prime\_curve}, \newline\texttt{klein49\_nef\_criterion\_both\_directions} \tabularnewline
Every-order upper bound & \texttt{Witnesses}: \texttt{all\_orders\_upper} \\
Uniform saturation & \texttt{Complete}: \texttt{ordinary\_saturation} \\
All three assertions & \texttt{NefFinal}: \texttt{klein49\_manuscript\_assertions} \\
\bottomrule
\end{tabular}
\end{table}

The formal final theorem has the numerical nef condition on all
irreducible-curve classes, the genuine Waldschmidt limit $13/2$, and the
genuine asymptotic resurgence supremum $16/13$, with no additional
mathematical hypotheses. The kernel axiom audit reports only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no
custom axioms, placeholder proofs, native decision procedures or unchecked
external computations are used by these theorems. The optional arithmetic
checker in Appendix~\ref{finite-check} is separate from Lean's proof terms.

\paragraph{Geometric scope.}
The formalization represents the blowup by its standard numerical curve
presentation: all exceptional classes and all strict transforms of
irreducible homogeneous plane curves. It proves the height-one-prime
presentation, independence of the equation's degree and point orders
from the chosen generator, the local exceptional factor on both charts,
and the signed intersection pairing and both directions of the
all-forms criterion. The scheme-level construction of the projective
blowup, properness, and its abstract intersection product are not
reimplemented in this pinned Mathlib version. Their standard geometric
identification is explained in Section~\ref{transfer}. This is a new
algebraic proof of the same assertions, not a claim that version~1's
complex-analytic uniformization argument was formalized.

\paragraph{Attribution and disclosure.}
This work is AI-assisted, including proof development, exact computation,
formalization, and exposition. Established coordinates, incidence facts,
known bounds and conjecture provenance are attributed to the primary
sources. The contribution asserted here is the explicit characteristic-13
certificate together with the unrestricted transfer and resulting
characteristic-zero proof, not a novelty claim for B\'ezout, the
finite-field irreducibility test or the Rees-algebra method themselves.
The manuscript and formal source are provided for independent review;
formal verification is not a substitute for scholarly evaluation of the
geometric interpretation or priority.

\appendix
\section{Exact finite arithmetic and replay}\label{finite-check}
Throughout, a pair $(a,b)$ denotes $a+bu$ with $u^2+u+2=0$. Multiplication
and the inverse of a nonzero pair are
\[
 (a,b)(c,d)=(ac-2bd,ad+bc-bd),\quad
 (a,b)^{-1}=\frac{(a-b,-b)}{a^2-ab+2b^2}.
\]
Use exact rational arithmetic for $\QQ(u)$; or reduce both entries
modulo $13$, using inverse in $\FF_{13}$ for the denominator. The companion
\texttt{certificate.py} is a standard-library-only arithmetic replay.
It constructs the normals in~\eqref{normals}, enumerates all unordered
cross products, normalizes by the first nonzero coordinate, and checks
all incidences in both fields, the mixed-jet orders by~\eqref{hasse}, the
norm certificate, the octic evaluations and the ranks below. To run it,
use \texttt{python3 certificate.py}. No numerical approximation is used.
The following table gives the exact counts checked by this separate
replay to bind the calculations to their stated inputs.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Check & Value \\
\midrule
Normals / pair intersections, before deduplication & $21/210$ \\
Distinct projective points in both fields & $49$ \\
Quadruple / triple point counts & $21/28$ \\
Distinct expanded nonzero monomials of $F$ & $111$ \\
Exact orders at all quadruples / triples & $2/5$ \\
Frobenius greatest-common-divisor tests & $28$ \\
Degree-$7$ evaluation rank & $36$ \\
Degree-$11$ and degree-$12$ evaluation ranks & $49$ each \\
Degree-$12$ octic times degree-four monomial rank & $42$ \\
\bottomrule
\end{tabular}
\end{center}

To make the norm test transparent, write the coefficient lists from
constant term to leading term (all entries are modulo $13$):
\begingroup\small
\begin{align*}
 A:&\quad [5,2,7,10,4,1,9,9,8,12,6,6,9,1,7,\\[-2pt]
   &\hspace{25pt}9,1,1,2,3,9,6,12,4,6,4,11,8,6],\\
 B:&\quad [6,12,4,5,2,6,3,2,1,9,2,12,0,4,7,\\[-2pt]
   &\hspace{25pt}9,10,4,12,1,11,6,6,10,7,1,9,12,1].
\end{align*}
\endgroup
An implementation need not form enormous exponents. Compute the monic
$N=11(A^2-AB+2B^2)$ and set $R_0=t$. For each $1\le j\le28$, compute
$R_j=R_{j-1}^{13}\bmod N$ by repeated squaring and apply the Euclidean
algorithm to $(N,R_j-t)$ over $\FF_{13}$. Every monic gcd must be $1$.
The resulting identities establish~\eqref{gcds}. These calculations
prove only the stated finite ingredients; the unrestricted implications
are the arguments of Sections~\ref{all-degree}--\ref{rise}.

\section{The octics and exact linear ranks}\label{octics}
Use $u^2+u+2=0$ in characteristic zero. Define
\begin{align*}
 f_0={}&(-2+3u)yz^7-7y^3z^5+7y^5z^3+(2-3u)y^7z\\
 &+(-7-7u)x^2yz^5+(7+7u)x^2y^5z-35x^4yz^3+35x^4y^3z,\\
 f_1={}&-4xz^7+(1-5u)xy^2z^5+(-25-15u)xy^4z^3\\
 &+(-5-3u)x^3z^5+(25+15u)x^3y^4z\\
 &+(5+3u)x^5z^3+(-1+5u)x^5y^2z+4x^7z,\\
 f_2(x,y,z)={}&f_1(x,z,y).
\end{align*}
These are three nonzero octics vanishing at all points of the complex
arrangement, verified by substituting the integral cross-product
coordinates using the preceding pair arithmetic.

For a degree $d$, form the evaluation matrix with columns indexed by
all triples of nonnegative exponents summing to $d$, and one row per
projective point. Compute its rank by Gaussian elimination over $k$.
The degree-seven matrix has size $49\times36$ and rank $36$. The
degree-eleven matrix has size $49\times78$ and rank $49$, while the
degree-twelve matrix has size $49\times91$ and rank $49$. Independently,
form the $45\times91$ coefficient matrix of the three octics times all
$15$ monomials of degree four; its rank is $42$ over $k$.
Every nonzero minor over $k$ certifies a nonzero minor in characteristic
zero: normalized projective rows differ from integral representatives
by invertible nonzero row scalars, and the coefficient entries of the
octics themselves are integral. The indicated ranks are therefore lower
bounds over $\CC$, which is precisely what Lemma~\ref{octic} needs.
The matching Lean span and evaluation certificates use exact
characteristic-zero identities and literal separating products of lines,
providing independently checked routes to the same rank claims.

\end{document}